\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace}
\usepackage{xcolor,xurl,placeins}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={A finite-scale centering-gap counterexample for symmetric decagons},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}
\PaperTitle{A finite-scale centering-gap counterexample for symmetric decagons}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{8 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(V\) be the vertex index, \(W\) its restriction to origin-centered
enclosing quadrilaterals, and \(\delta\) the linear Banach--Mazur distance
excess from the affine-regular hexagon. The sharp limiting decagon
coefficient \(1/4\) suggests the inequality \(W-V\le \delta^2/4\).
Conditional on the hexagon results and local comparisons specified below,
we construct origin-symmetric decagons \(K_h\) for which
\(0<\delta(K_h)\le h\) and
\[
 W(K_h)-V(K_h)-\delta(K_h)^2/4
 \ \ge\ \frac{49\sqrt2-50}{32}\,h^3-O(h^4).
\]
Thus the inequality fails arbitrarily close to the hexagon. Changing
the split slope preserves the distance sandwich and keeps the split
vertices inside the off-center comparison. A first-order drift of the
inserted vertex resolves a gauge tie at the off-center star. The argument
compares the actual centered minimum with this feasible quadrilateral.
\end{abstract}
\PaperAssuranceStatus{The counterexample is provisional and depends on
earlier mathematical results identified in the paper. A written proof,
AI reviews of the candidate argument and manuscript, and finite exact checks support
the conclusion. Treating it as established requires further examination
of the continuous proof and its imported premises. No qualified human
mathematical examination or formal proof verification is documented.}
\section{The finite-scale question}\label{sec:introduction}

For an origin-symmetric planar convex body \(K\), let
\(\|x\|_K=\inf\{a>0:x\in aK\}\). The vertex index \(V(K)\) is the
infimum of \(\sum_i\|p_i\|_K\) over finite families with
\(K\subset\operatorname{conv}\{p_i\}\) \cite{bezdek}. Define \(W(K)\)
by restricting to origin-centered quadrilaterals with four extreme vertices.
Each is a parallelogram \(\operatorname{conv}\{\pm p,\pm q\}\), with
linearly independent generators and cost \(2\|p\|_K+2\|q\|_K\).
Both quantities are invariant under invertible linear maps and \(V\le W\).
Write
\[
 H=\operatorname{conv}\{\pm e_1,\pm e_2,\pm(1,1)\},
 \qquad
 \delta(K)=\inf\{\rho-1:H\subset LK\subset \rho H,\ L\in\mathrm{GL}_2(\mathbb R)\}.
\]
In coordinates \(H=\{(x,y):\max(|x|,|y|,|y-x|)\le1\}\).

The sharp limiting value of \((W-V)/\delta^2\) for origin-symmetric decagons
approaching \(H\) is \(1/4\) \cite{quarter}. The edge-vertex stability result
\cite{edge} bounds the excess over \(\delta^2/4\) by \(O(\delta^3)\) near
\(H\). These results leave open the sign of the excess at positive distance.

\begin{theorem}\label{thm:counterexample}
Assume the predecessor inputs specified below. There exist \(h_0>0\),
\(C>0\) and a family of genuine origin-symmetric decagons \(K_h\) such that
for \(0<h<h_0\),
\[
 0<\delta(K_h)\le h,\qquad
 W(K_h)-V(K_h)-\frac{\delta(K_h)^2}{4}
 \ge \frac{49\sqrt2-50}{32}\,h^3-C h^4>0.
\]
\end{theorem}

The construction starts with the split-corner and edge-insertion witness
of \cite[\S7, (7.1)--(7.2)]{quarter}, reused in \cite[\S6]{edge}.
We change the split slope by order \(h\), moving the split vertex by order
\(h^2\) to preserve the distance sandwich and the off-center containment.
We also let the inserted vertex drift at first order to resolve a tie
between two gauge forms in the off-center comparison. The main step is
to identify the \emph{global}
centered minimum. In the orientation with radial vertices on the perturbed
diagonal, two active gauge forms force a centered minimum onto a
one-parameter contact family. Centered costs in the other orientations
are separated at order \(h\) using the old-octagon comparison. The cubic
calculation then uses this actual centered cost and the cost of one
feasible off-center quadrilateral. Its positive sign already gives a
violation with \(h^2/4\) in place of \(\delta(K_h)^2/4\).

\paragraph{Predecessor inputs.}
We use \(W(H)=3+2\sqrt2\) (H1, from \cite{hex}) and the centered
members of the complete equality family (H2, \cite[Lemma~3.1]{equality}).
In these coordinates the three centered orientations are related by
\(R(x,y)=(x-y,x)\). The orientation indexed by \(2\) has a pair of vertices
on the line through \((1,1)\). For the two competing orientations we also use the
old splitting-octagon lower objectives derived inside the proof of
\cite[Lemma~7.5]{quarter}, before the insertion and gauge-loss estimates
for that paper's decagon. Section~\ref{sec:minimum} specifies the interface
and the separate transfer to the present family. These imports are
used conditionally.

\paragraph{Notation.}
Use
\[
 r=\sqrt2,\quad T=1+r,\quad G=2+r,\quad
 B=T/2,\quad s_0=2-r,\quad \tau=r-1,\quad C_*=3+2r .
\]
All error terms are as \(h\downarrow0\), with uniformity stated when
additional variables range over a fixed neighborhood.

\section{The decagon and its distance bound}\label{sec:geometry}

For a small positive parameter $h$, set
\[
  \gamma=G-9h,\qquad
  M=\begin{pmatrix}1+h&0\\ \gamma h&1\end{pmatrix},\qquad E=Me_1,
\]
and define
\begin{align*}
  C_h&=\left(1-\frac{h^2}{1-\gamma h},\,1+h\right),
  &v&=M^{-1}C_h=(A,D),
  &w&=(-1+rh,\gamma rh),\\
  s&=s_0+\frac54h,
  &m&=\gamma-1+\frac1s,
  &z&=(-s,1-s+smh).
\end{align*}
The body is
\begin{equation}\label{eq:family}
  K_h=\operatorname{conv}\{\pm e_1,\pm v,\pm e_2,\pm z,\pm w\}.
\end{equation}
The split from $-e_1$ to $w$ has slope $G-9h$. The change from slope $G$
in the original witness \cite[\S7, (7.1)--(7.2)]{quarter} moves $w$ at
order $h^2$. It keeps $Mw$ inside the outer diagonal strip and gives the
off-center comparison slack at the split. The choice of $v=M^{-1}C_h$
keeps $(1,1)$ on the transformed edge $[E,C_h]$. For the insertion,
we replace the fixed offset from $s_0$ by the drift $5h/4$. This drift
resolves the gauge tie at the off-center star in Section~\ref{sec:enclosures},
while the choice of $m$ puts $Mz$ on the outer diagonal strip.
We will use the expansions
\begin{equation}\label{eq:corner-expansion}
  A=1-h+O(h^3),\qquad D=1-Th+(G+9)h^2+O(h^3),
\end{equation}
which follow from $A=(C_h)_x/(1+h)$ and $D=1+h-\gamma hA$.

\begin{lemma}\label{lem:sandwich}
For all sufficiently small $h>0$, the ten points in \eqref{eq:family}
are extreme and
\[
  H\subset MK_h\subset (1+h)H,\qquad 0<\delta(K_h)\le h.
\]
\end{lemma}

\begin{proof}
The point $(1,1)$ belongs to $[E,C_h]$, with weight
$(1-\gamma h)/(1+h-\gamma h)$ on $C_h$. Also $M^{-1}e_2=e_2$, and
\[
  M^{-1}e_1=e_1+\frac{-w-e_1}{r(1+h)}\in[e_1,-w].
\]
Central symmetry gives the other three vertices of $H$.

For the outer inclusion, the strip tests for $(1+h)H$ are the bounds
$|x|,|y|,|y-x|\le 1+h$. At $E$ the $x$-strip is tight, and
$x-y=1+(1-\gamma)h<1+h$. At $C_h$ the $y$-strip is tight and $x<1$.
At $e_2$ the $y$ and $y-x$ forms both give one. At $Mz$ only $y-x$
has limiting absolute value one, and
\[
  (Mz)_y-(Mz)_x=1+s(m-\gamma+1)h=1+h.
\]
At $Mw$ the $x$-strip gives $1+(1-r)h+O(h^2)$, and
\[
  (Mw)_y-(Mw)_x=1+h+(11-8r)h^2-9rh^3<1+h,
\]
since $8r>11$. Every remaining strip has strict limiting slack.

The rays through $e_1,v,e_2,z,w,-e_1$ are in the indicated angular order.
At $h=0$ their directions are distinct and successive except for the last
pair, whose determinant for $h>0$ is $\gamma rh>0$. The consecutive
angular sectors and their opposites show that the cyclic polygon is simple.
The turns $\det(b-a,c-b)$ of consecutive triples have the following leading
terms along the first half of its boundary.
\[
  \begin{array}{c|ccccc}
    b&v&e_2&z&w&-e_1\\ \hline
    \text{leading term}&1&s_0&\tau h&G(1-s_0)h&rh
  \end{array}
\]
In particular, the turn at $z$ is
$sh\bigl(m-(\gamma-1)r-rmh\bigr)$, and $m$ tends to
$m_0=T+1/s_0$, with $m_0-G=r/2$. The opposite turns have the same signs,
so the polygon is strictly convex and all ten vertices are extreme.

The sandwich gives $\delta(K_h)\le h$. If $\delta(K_h)=0$, sandwich maps
with outer factors tending to one and their inverses are bounded because
both bodies contain a neighborhood of the origin and are bounded. An
invertible limit of these maps would take $K_h$ onto $H$, contradicting
their different numbers of extreme vertices.
\end{proof}

\section{Contact enclosures and their actual costs}\label{sec:enclosures}

Write $n_u=(-1+mh,1)$ for the facet form on $[e_2,z]$ and $n_\ell$
for the one on $[z,w]$, each normalized to take value one on its edge.
The other three forms along the half-boundary are
\[
  n_0=\left(1,\frac{1-A}{D}\right),\qquad
  n_1=\left(\frac{1-D}{A},1\right),\qquad
  n_4=\left(-1,\frac1\gamma\right),
\]
on $[e_1,v]$, $[v,e_2]$, and $[w,-e_1]$, respectively. The gauge of $K_h$
is the maximum of these five forms and their negatives.

For radial parameters $Q,S$ with $Z=Q+S$, set
\begin{equation}\label{eq:contacts}
  \begin{aligned}
    p(Q,S)&=\frac{\bigl(AS[(A-D)Q-1],\ DQ[1+(A-D)S]\bigr)}{AQ+DS-1},\\
    P(Q,S)&=(p(Q,S),-Qv,-p(S,Q),Sv).
  \end{aligned}
\end{equation}
The two incidence equations for $[p,-Qv]$ through $-e_1$ and $[Sv,p]$
through $e_2$ determine $p=p(Q,S)$.
\[
  -QD p_x+(QA-1)p_y=QD,\qquad
  (1-SD)p_x+SAp_y=SA.
\]
Negation and interchange of $Q,S$ give the two other anchor incidences.
We use two choices of the parameters. The centered branch has
$Q=S=Z/2$, with $Z$ in a fixed neighborhood of $T$. The off-center
comparison uses
\begin{equation}\label{eq:chosen-branch}
  z_*=\frac{T^2}{4},\qquad \nu=\frac18,\qquad
  Z=T+z_*h,\qquad Q=1+\nu h,\qquad S=Z-Q.
\end{equation}
The positive choice of $\nu$ puts $Q$ strictly above $1$ and $S$ tends
to $r>1$, so $\pm v$ are strictly inside the radial diagonal.

\begin{lemma}\label{lem:branches}
Both branches give enclosing quadrilaterals with four actual vertices
for all sufficiently small $h>0$. Their gauge costs are
\begin{equation}\label{eq:branch-cost}
  F_h(Q,S)=Z+n_u\cdot p(Q,S)+n_u\cdot p(S,Q).
\end{equation}
\end{lemma}

\begin{proof}
At $h=0$ the limiting star $p(Q,S)$ is $(-S,Q)/(Z-1)$. The line between
the two stars crosses the radial diagonal on $y=x$ at the coordinate
$(Q-S)/(2(Z-1))$, strictly between $-Q$ and $S$ for the limiting choices
$(B,B)$ and $(1,r)$. Thus the quadrilaterals are strictly convex in the
indicated cyclic order, also for nearby parameters. The anchor $-e_1$ is
in the relative interior of $[p,-Qv]$ with weight $(Z-1)/Z$ on $p$ at the
limit, and $e_2$ has the same weight on $p$ in $[Sv,p]$. The other two
anchors follow by negation and interchange. All nonincident anchor tests
have strict limiting slack. The insertion $z$ tends to an interior point
of $[-e_1,e_2]$, and the two anchors touch distinct sides, so the insertion
tests have strict limiting slack as well. For positive $h$, the points
$\pm v$ lie in the interior of the radial diagonal because $Q,S>1$.

The remaining limiting contacts occur at the split, where $w$ tends to
$-e_1$ and $-w$ tends to $e_1$. The relevant inward determinant is
\[
  \det\bigl(-Qv-p(Q,S),w-p(Q,S)\bigr)
  =\frac{ArZh\{\gamma-Q(\gamma A-D)\}}{AQ+DS-1}.
\]
Negation and interchange give the residual at $-w$ with $S$ in place of
$Q$. For small $h$, the denominators and $\gamma A-D$ are positive.
Both containment tests are equivalent to the upper bound
$\gamma/(\gamma A-D)$ on $Q$ and $S$. By \eqref{eq:corner-expansion},
\[
  \frac{\gamma}{\gamma A-D}=r+\frac{G+9}{T^2}h+O(h^2).
\]
The centered parameters satisfy both bounds with fixed slack since $B<r$.
In \eqref{eq:chosen-branch}, the $Q$ bound also has fixed slack. The $S$
bound follows from the positive coefficient of $h$ in its slack.
\[
  \frac{G+9}{T^2}-(z_* -\nu)=\frac{227-156r}{8}>0.
\]
This proves containment of all generators. The strict limiting tests on
the centered branch hold uniformly on a sufficiently small closed
interval of $Z$ about $T$.

It remains to identify the gauge at the stars. At $p(Q,S)$ the limiting
forms $n_u$ and $n_\ell$ both give $-p_x+p_y$. This exceeds each of the
other signed forms in the limit because $p_x<0<p_y$ and $G>1$. To compare
$n_u$ with $n_\ell$, use the positive denominator $d_\ell=\det(z,w)$
in the normalized outward form for the edge $[z,w]$. The second
component of $n_u-n_\ell$ is
\[
  \frac{sh\bigl(m-(\gamma-1)r-rmh\bigr)}{d_\ell}>0,
\]
by the turn calculation in Lemma~\ref{lem:sandwich}. The difference
vanishes at $z$, so it is a positive multiple of $(z_y,s)$. At $h=0$,
\[
  z_y p_x+s p_y=\frac{s_0Q-(1-s_0)S}{Z-1}.
\]
The right side is positive at both centered stars since $s_0>1/2$. It is
also positive at $p(S,Q)$ on the off-center branch, where the numerator
is $s_0r-(1-s_0)=\tau$. At $p(Q,S)$ on that branch it vanishes, so we
retain the first correction. The numerator over $AQ+DS-1$ is
\[
  z_y AS[(A-D)Q-1]+sDQ[1+(A-D)S].
\]
Substituting \eqref{eq:corner-expansion} and \eqref{eq:chosen-branch}
gives its coefficient of $h$ as
\[
  T\frac54+\nu-\tau z_*+2-3r=\frac{25-16r}{8}>0.
\]
At the tied off-center star this gives a positive gauge margin of order
$h^2$. The normal difference and the dot product with $(z_y,s)$ each
vanish linearly. Thus $n_u$ selects the gauge at $p(Q,S)$ and $p(S,Q)$,
and its negative selects the gauge at the negated star. The radial gauges are $Q$ and
$S$ since $v$ is a vertex of $K_h$. Adding the four values gives
\eqref{eq:branch-cost}.
\end{proof}

\section{The actual centered minimum}\label{sec:minimum}

We first reduce a centered minimum in the diagonal orientation to the
one-variable cost in Section~\ref{sec:enclosures}. We then use the old
octagon to exclude the other two limiting orientations.

For fixed $h$, a minimizing sequence has bounded vertices. Indeed, the
trial enclosure gives a uniform cost bound, and $K_h$ lies in a fixed
Euclidean ball, so its gauge bounds each vertex norm from below by a
fixed positive multiple. The limit of the convex hulls of the two
opposite pairs still contains $K_h$. Its two generators are linearly
independent because $K_h$ has interior. This proves attainment.

As $h\to0^+$ the bodies converge to $H$ and contain the fixed diamond
$\operatorname{conv}\{\pm e_1,\pm e_2\}$. The common inball converts
Hausdorff convergence into mutual dilations tending to $1$, hence the
gauges converge uniformly on bounded sets. Any sequence of minimizing
quadrilaterals has a subsequential limit containing $H$. Its cost is
at most $C_*$ by the trial at $Z=T$, and at least $C_*$ by (H1).
By (H2), up to the signs and ordering of the two generators, its
star and radial vertex are one of the three pairs below, with $a=T/r$.
The other two vertices are their negatives.
\[
\begin{array}{c|cc}
\text{orientation} & \text{star} & \text{radial vertex}\\ \hline
0 & (a,a/2) & (0,B)\\
1 & (a/2,a) & (-B,0)\\
2 & (-a/2,a/2) & (-B,-B)
\end{array}
\]

\subsection{The diagonal orientation and the reset}

In orientation $2$, write the vertices as $p,q,-p,-q$ in cyclic
order, with $q$ tending to $-B(1,1)$. The facet normals $n_0,n_1$
of Section~\ref{sec:enclosures} give
\[
 L=\frac{D}{A+D}n_0+\frac{A}{A+D}n_1=\frac{(1,1)}{A+D},
 \qquad Q=-L\cdot q,\qquad \xi=(n_0-n_1)\cdot q.
\]
Solving the two coordinate equations yields
\begin{equation}\label{eq:cusp-coordinates}
 q=-Q(A,D)+\frac{AD}{(A+D)(A+D-1)}\,\xi(1,-1).
\end{equation}
The values of $-n_0$ and $-n_1$ at $q$ are $Q-\frac{A}{A+D}\xi$
and $Q+\frac{D}{A+D}\xi$, respectively. Both weights stay bounded
below by a fixed $c>0$, so the radial gauge is at least
$Q+c|\xi|$. Setting $\xi=0$ at fixed $Q$ resets the radial vertex
to $-Qv$.

Containment at $-e_1$ and $e_2$ in the sides adjacent to the star
gives necessary inequalities
\[
 U(q)p\ge b(q),\qquad
 U(q)=\begin{pmatrix}q_y&-q_x-1\\1+q_y&-q_x\end{pmatrix},
 \qquad b(q)=\begin{pmatrix}-q_y\\-q_x\end{pmatrix}.
\]
These inequalities follow by taking the inward side determinants
on $[p,q]$ at $-e_1$ and on $[-q,p]$ at $e_2$. Let
$\pi(q)=U(q)^{-1}b(q)$ be the equality solution. At $h=\xi=0$,
the two weights solving $U(q)^\mathsf{T}\omega=n_u$ are both
$1/(2Q-1)$, so they remain positive in a fixed neighborhood of
$(h,Q,\xi)=(0,B,0)$. Hence the two star gauges have sum at least
$\Sigma_h(Q,\xi)=2n_u\cdot\pi(q)$.

The key cancellation is $\partial_\xi\Sigma_0(Q,0)=0$ for every
nearby $Q$. To see it, differentiate $U(q)\pi(q)=b(q)$ using
\eqref{eq:cusp-coordinates}. At the reset and $h=0$ both row
derivatives are proportional to $(-1,-1)$, which annihilates
$\pi(q)=(-Q,Q)/(2Q-1)$. The two right-hand side derivatives are
opposite. Pairing them with the equal weights gives zero. Choose
a fixed outer neighborhood with $|\partial_\xi\Sigma_h|\le c$,
then choose an inner neighborhood so that every segment from
$(Q,\xi)$ to $(Q,0)$ stays in the outer one. In the inner
neighborhood the total cost is at least
\begin{equation}\label{eq:centered-reset}
 2Q+2c|\xi|+\Sigma_h(Q,\xi)\ge F_h(Q,Q)+c|\xi|.
\end{equation}
Here $\pi(-Qv)=p(Q,Q)$ by the exact incidences of
Section~\ref{sec:enclosures}. For $2Q$ in a sufficiently small
fixed closed interval $I$ about $T$, that section supplies a
centered enclosure of cost $F_h(Q,Q)$ at the reset.

\subsection{Excluding the two other orientations}

We use the pre-insertion lower bounds in the proof of
\cite[Lemma~7.5, pp.~14--16]{quarter} for the splitting octagon
\[
 K_h^0=\operatorname{conv}\{\pm e_1,\ \pm(1-h,1-Th),\
                         \ \pm e_2,\ \pm(-1+rh,2Th)\}.
\]
In orientation $0$ the balanced reset gives the first-order
coefficient $\kappa_0=BT$. In orientation $1$ the clamp of the
full objective gives $\kappa_1=B(r-3)$. Specifically, along
centered enclosures containing $K_h^0$ and tending to orientation
$i$, the old cost is at least $C_*+\kappa_i h+o(h)$. These lower
bounds apply along arbitrary localizing sequences in the two
orientations. They are obtained on $K_h^0$ before the insertion
in the cited proof.

Deleting $\pm z$ from $K_h$ gives an octagon within Hausdorff
distance $O(h^2)$ of $K_h^0$. The change in $(A,D)$ relative to
$(1-h,1-Th)$ is $O(h^2)$, and the change in the second coordinate
of $w$ is $-9rh^2$, since $Gr=2T$. The common diamond gives a
common inball, so dilation by $1+O(h^2)$ makes any enclosure of
$K_h$ an enclosure of $K_h^0$ without changing its limiting
orientation.

To transfer the lower cost bound, let $N_{\rm old}$ and $N_{\rm new}$
be the gauges of $K_h^0$ and $K_h$. Near the two competing stars,
each gauge selects the corresponding axis form with a fixed limiting
gap over its competitors. The corresponding forms differ by $O(h^2)$.
For a bounded radial vertex $q$ in one of these orientations we have
\begin{equation}\label{eq:directional-gauge-loss}
 N_{\rm old}(q)-N_{\rm new}(q)\le C h^2+C h|q_\perp|,
 \qquad
 q_\perp=\begin{cases}q_x,&q\text{ near }(0,B),\\
                       q_y,&q\text{ near }(-B,0).
          \end{cases}
\end{equation}
Indeed, near $(0,B)$ the old axis form is $O(h^2)$ from $n_1$,
and the other old form
$n_2=(-(1-2Th)/(1-rh),1)$ differs from $n_u$ by $O(h)$ in the
first coordinate only. Near $(-B,0)$ the three old forms to check
are $-n_0^0,n_2,(-1,1/G)$, where $n_0^0$ is the old version of
$n_0$. Compare them with $-n_0,n_\ell,(-1,1/\gamma)$.
The first coordinates of $n_2$ and $n_\ell$ both equal
$-1+Gh+O(h^2)$. For $n_\ell$ this follows from
$n_\ell\cdot w=1$ and $(n_\ell)_y=1+O(h)$. Their second
coordinates differ by $O(h)$. The short facet changes by $O(h)$
in its second coordinate only, while $n_0^0-n_0=O(h^2)$.
The remaining old forms have fixed limiting gaps. Negation gives
the opposite rays.

Here $q_\perp\to0$ on any localizing sequence, so the directional
loss is $o(h)$. Separately, homogeneity shows that the dilation
changes the old cost by only $O(h^2)$ on the bounded vertices.
Thus the two old lower coefficients transfer to the new centered
cost. The main trial at $Z=T$ has coefficient
$\kappa_2=B(G-rm_0)=-BT$, as the expansion in Section~\ref{sec:cubic}
shows. The differences $\kappa_0-\kappa_2=C_*$ and
$\kappa_1-\kappa_2=1$ are both positive. No minimizing sequence
with $h\to0^+$ can therefore tend to either competing orientation.
By compactness every minimizer is in the inner neighborhood of
the diagonal orientation for small $h$, and its $2Q$ belongs to
$I$. Combining \eqref{eq:centered-reset} with the feasible centered
branch on $I$ gives the actual minimum
\begin{equation}\label{eq:actual-centered-minimum}
 W(K_h)=\min_{Z\in I} F_h(Z/2,Z/2).
\end{equation}

\section{The cubic excess}\label{sec:cubic}

The two trials use the same total radius $Z=Q+S$. At fixed $Z$,
their cost difference comes from the product $\Pi=QS$. Put
$\ell=A-D$ and $\zeta=1-mh$. Substitution in the star formula gives
\[
 n_u\cdot p(Q,S)=
 \frac{\zeta AS+DQ+\ell QS(D-\zeta A)}{AQ+DS-1}.
\]
Adding the expression with $Q,S$ exchanged yields
\begin{equation}\label{eq:product-cost}
 F_h(Q,S)=Z+
 \frac{Z^2(\zeta A^2+D^2)-Z(\zeta A+D)
             +(A+D)Z\ell(D-\zeta A)\Pi}
      {ADZ^2-(A+D)Z+1+\ell^2\Pi}.
\end{equation}
The denominator tends to $(Z-1)^2$ and is bounded away from zero
on the fixed closed interval $I$ for bounded $\Pi$. The
parameters in \eqref{eq:family} are analytic at $h=0$. In particular,
\begin{align*}
 A&=1-h+O(h^3), & D&=1-Th+(G+9)h^2+O(h^3),\\
 \ell&=rh+u_2h^2+O(h^3), & u_2&=-G-9,\\
 m&=m_0+m_1h+O(h^2), & m_1&=-9-\frac{5}{4s_0^2},\qquad
 m_0=T+\frac1{s_0}.
\end{align*}

\subsection{Reoptimizing the centered radius}

The zeroth- and first-order terms of \eqref{eq:product-cost} are
independent of $\Pi$. They are
\[
 G_{\rm rad}(Z)=Z+\frac{2Z}{Z-1},\qquad
 f_1(Z)=\frac{Z[G-m_0(Z-1)]}{(Z-1)^2}.
\]
For the centered cost the expansion $G_{\rm rad}+hf_1+O(h^2)$
holds uniformly with two $Z$ derivatives on a fixed smaller
interval about $T$, by analyticity and the denominator bound.
The function $G_{\rm rad}$ has its unique minimum at $T$, since
$G_{\rm rad}(Z)-C_*=(Z-T)^2/(Z-1)$. The centered minimum on $I$
from \eqref{eq:actual-centered-minimum} therefore lies in the
interior of this smaller interval for small $h$. There its cost
function has strictly positive curvature, bounded above and
away from zero, since $G_{\rm rad}''(T)=r$.

Set $z_*=-f_1'(T)/r=T^2/4$ and $Z_0=T+z_*h$. The derivative
of the centered cost at $Z_0$ is $O(h^2)$ by the expansion.
It vanishes at the minimizer $Z_c$, so the curvature bound gives
$Z_c-Z_0=O(h^2)$. Taylor expansion at $Z_c$ then gives
\begin{equation}\label{eq:centered-radius-cost}
 W(K_h)=F_h(Z_0/2,Z_0/2)+O(h^4).
\end{equation}
Stationarity is what makes the cost error quadratic in the
radius error.

\subsection{The product comparison}

Regard the right side of \eqref{eq:product-cost} as a function of
$(Z,\Pi)$ and differentiate with respect to $\Pi$ at fixed $Z$.
For the parts of the fraction independent of $\Pi$, write the
first two coefficients as
\[
\begin{aligned}
 a_0&=2Z(Z-1), & a_1&=-Z^2(m_0+2G)+Z(m_0+G),\\
 d_0&=(Z-1)^2, & d_1&=-GZ(Z-1),
\end{aligned}
\]
with $a_j$ from the numerator and $d_j$ from the denominator.
The numerator coefficient of $\Pi$ is $b_2h^2+b_3h^3+O(h^4)$,
where
\[
\begin{aligned}
 b_2&=2Zr(m_0-r),\\
 b_3&=Zr[-2m_0-G(m_0-r)]
       +2Z[r(m_1-u_2)+u_2(m_0-r)].
\end{aligned}
\]
The denominator coefficient of $\Pi$ is
$\ell^2=2h^2+2ru_2h^3+O(h^4)$. In the derivative of the fraction,
the numerator is independent of $\Pi$ and begins at order $h^2$.
The $\Pi$ term in the squared denominator first contributes at
order $h^4$. Thus $\partial_\Pi F_h=h^2k_2(Z)+h^3k_3(Z)+O(h^4)$,
uniformly between the two products, with
\[
\begin{aligned}
 k_2&=\frac{b_2}{d_0}-\frac{2a_0}{d_0^2},\\
 k_3&=\frac{b_3}{d_0}-\frac{b_2d_1}{d_0^2}
       -\frac{2a_1+2ru_2a_0}{d_0^2}+\frac{4a_0d_1}{d_0^3}.
\end{aligned}
\]
The coefficient $k_2$ of $h^2$ in $\partial_\Pi F_h$ satisfies
$k_2(T)=T^2$ and $k_2'(T)=-G$. Substitution in the second formula gives
$k_3(T)=-35G/8$.

At $Z=Z_0$, the off-center trial has $Q=1+\nu h$, $\nu=1/8$,
and $S=Z_0-Q$. The products differ by
\[
 \frac{Z_0^2}{4}-QS=\frac{(S-Q)^2}{4}
 =\frac{\tau^2}{4}+\frac{\tau}{2}(z_*-2\nu)h+O(h^2).
\]
Integrate $\partial_\Pi F_h$ over this product interval. Since
$T\tau=1$, the quadratic coefficient is $1/4$. The cubic
coefficient is
\[
\begin{aligned}
 &\frac{\tau^2}{4}\bigl(k_3(T)-Gz_*\bigr)
     +\frac{T^2\tau}{2}(z_*-2\nu)\\
 &\qquad=\frac{14+11r}{16}+\frac{s_0m_1}{4}-\frac{s_0u_2}{8}-T\nu
 =\frac{49r-50}{32}.
\end{aligned}
\]
In particular the difference of the two trial costs is
\[
 F_h(Z_0/2,Z_0/2)-F_h(Q,S)
 =\frac{h^2}{4}+\frac{49r-50}{32}h^3+O(h^4).
\]
All error bounds here come from analytic expansions on the fixed
intervals with nonvanishing denominators.

By the feasible off-center enclosure of Section~\ref{sec:enclosures},
$V(K_h)\le F_h(Q,S)$. Combining this inequality with
\eqref{eq:centered-radius-cost} and $0<\delta(K_h)\le h$ gives a
fixed $C$ with
\[
 W(K_h)-V(K_h)-\frac{\delta(K_h)^2}{4}
 \ge \frac{49r-50}{32}h^3-Ch^4.
\]
Since $2\cdot49^2>50^2$, the right-hand side is positive for all
sufficiently small $h>0$. This proves the claimed excess.

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\begingroup
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
  {1.5ex plus .3ex minus .2ex}{-.75em}{\normalfont\normalsize\bfseries}}
\makeatother

\paragraph{Scope and further directions.}
Theorem~\ref{thm:counterexample} supplies a positive cubic lower bound along
one family. It leaves the sharp intrinsic cubic coefficient, the exact
unrestricted minimum, and an effective upper endpoint for \(h\) open.
The metric estimate enters the proof as an upper bound for \(\delta(K_h)\).

\paragraph{Research standard, status and verification.}
The governing protocol is the author's own \emph{AI Assisted Mathematical
Research Public Release Standard} (AIM-R), version~2.6, editorial
edition~2 \cite{aimr}, with its organization and readability companion
\cite{guide}. The theorem is a provisional analytic candidate. The
computations verify selected identities, finite jets and sign comparisons. The
continuous localization, global minimization and small-parameter
uniformity rely on the written argument and its stated predecessor inputs.

\paragraph{AI assistance and actual human assessment.}
The author directed the investigation and manuscript preparation. Codex and
its participating AI lanes helped develop the geometry, minimization and
exact checks and prepared the text and support material. In a separate
briefed component review, ChatGPT reviewed the RP1 proof note. Claude
(Anthropic) provided substantive adversarial AI review of the complete
manuscript before this editorial correction. Both reviews support the
argument conditional on H1, H2 and the mapped old-octagon bounds. Claude's
finding clarified the distinct roles of the split slope and insertion
drift. In a separate exposition audit, ChatGPT reconstructed representative
arguments from the article before reading earlier reviews and found no
required exposition repair. The report records the exact reviewed versions
and the limits of each review. Qualified human mathematical examination
and formal proof verification are undocumented.

\paragraph{Tools and supporting material.}
The companion Verification and Reproducibility Report, at
\path{report/PLANAR_DECAGON_FINITE_SCALE_VERIFICATION_REPORT_V1_20261108.pdf}
inside the support ZIP, identifies the premises and maps the proof and
exact checks to the claim.

\paragraph{Reuse and corrections.}
Original material is offered under CC0 1.0. Included third-party materials
retain their own terms. The author's corrections form is at
\mbox{\small\url{https://tally.so/r/XxVr7O}}.
\endgroup

\Needspace{8\baselineskip}

\end{document}